\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}

\usepackage[letterpaper,left=1.12in,right=1.12in,top=1.00in,bottom=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools,microtype,enumitem}
\usepackage{booktabs,tikz}
\usepackage[unicode,bookmarksnumbered,hidelinks]{hyperref}
\usepackage{cite}
\usepackage{bookmark}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  filecolor=blue,
  urlcolor=blue,
  citecolor=cyan
}
\colorlet{navy}{blue}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{claim}{Claim}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{corollary}[theorem]{Corollary}

\allowdisplaybreaks
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\av}{\operatorname{av}}
\newcommand{\eps}{\varepsilon}

\begin{document}

\title{The minimum degree threshold for largest triangle-free subgraphs to be bipartite}

\author{Wanfang Chen\footnote{Email: chenwanfang@ustc.edu.cn}\\
\small School of Mathematical Sciences, University of Science and Technology of China,\\
\small Hefei 230026, P.R. China\\[0.8em]
Jiabao Yang\footnote{Email: jbyang1215@nju.edu.cn}\\
\small School of Mathematics, Nanjing University, Nanjing 210093, P.R. China}

\date{}
\maketitle

\begin{abstract}
Erd\H{o}s asked for conditions on a graph $G$ under which $t(G)=b(G)$, where $t(G)$ and $b(G)$ denote the maximum numbers of edges in a triangle-free subgraph and a bipartite subgraph of $G$, respectively.
Let $\delta_c$ be the least number so that any graph $G$ on $n$ vertices with minimum degree $\delta_c n$ has $t(G)=b(G)$.
Balogh, Keevash, and Sudakov extended earlier results of Bondy, Shen, Thomass\'e, and Thomassen by proving that $3/4\le\delta_c<0.791$.
In this paper, we prove that $\delta_c=3/4$, which confirms a conjecture of Balogh, Keevash, and Sudakov.
\end{abstract}

\section{Introduction}

For a graph $G$, we denote its vertex set by $V(G)$, its edge set by $E(G)$, and its minimum degree by $\delta(G)$.
Let $e(G)=|E(G)|$.
A graph is called \emph{triangle-free} if it contains no copy of $K_3$.
Let $t(G)$ and $b(G)$ denote the numbers of edges in a largest triangle-free subgraph and a largest bipartite subgraph of $G$, respectively.
Since every bipartite graph is triangle-free, we have $b(G)\le t(G)$.
By Mantel's theorem~\cite{Mantel}, a triangle-free graph of order $n$ has at most $\lfloor n^2/4\rfloor$ edges.
Since the complete bipartite graph with parts of sizes $\lfloor n/2\rfloor$ and $\lceil n/2\rceil$ attains this bound, it follows that $t(K_n)=b(K_n)=\lfloor n^2/4\rfloor$.
For the $5$-cycle, however, we have $b(C_5)=4<5=t(C_5)$.

Erd\H{o}s~\cite{Erdos} asked for conditions on $G$ which guarantee that $t(G)=b(G)$.
For graphs of order $n$, Bondy, Shen, Thomass\'e, and Thomassen~\cite{BSTT} proved that the condition $\delta(G)\ge17n/20$ suffices.
Following Balogh, Keevash, and Sudakov~\cite{BKS}, let $\delta_c$ be the least number so that any graph $G$ on $n$ vertices with $\delta(G)\ge\delta_c n$ has $t(G)=b(G)$.
In this notation, the results of Bondy et al.~\cite{BSTT} imply that $27/40\le\delta_c\le17/20$.
In 2006, Balogh, Keevash, and Sudakov~\cite{BKS} improved both bounds.

\begin{theorem}[Balogh, Keevash, and Sudakov~\cite{BKS}]\label{thm:sharp}
We have $3/4\le\delta_c<0.791$.
For every $c<3/4$, there exists a graph $G$ with $\delta(G)\ge c|V(G)|$ and $t(G)>b(G)$.
\end{theorem}

To obtain the lower bound in Theorem~\ref{thm:sharp}, Balogh, Keevash, and Sudakov~\cite{BKS} partitioned $n$ vertices into five sets $V_0,\ldots,V_4$ of equal size.
They joined every pair of vertices in the same set or in two consecutive sets, with subscripts taken modulo $5$.
The edges between consecutive sets alone form a triangle-free subgraph with $5(n/5)^2=n^2/5$ edges.
By joining each remaining pair independently with probability slightly less than $3/8$, they obtained graphs $G$ with $b(G)<n^2/5\le t(G)$ and $\delta(G)/n$ arbitrarily close to $3/4$ from below.

They conjectured that $\delta_c=3/4$.

\begin{conjecture}[Balogh, Keevash, and Sudakov~\cite{BKS}]\label{conj:BKS}
For every $\eps>0$ and sufficiently large $n$, if $G$ is a graph on $n$ vertices with $\delta(G)\ge(3/4+\eps)n$, then $t(G)=b(G)$.
\end{conjecture}
The equality $t(G)=b(G)$ in Conjecture~\ref{conj:BKS} holds if and only if \emph{at least one} largest triangle-free subgraph of $G$ is bipartite.
The proof of Balogh, Keevash, and Sudakov~\cite{BKS} shows that \emph{every} largest triangle-free subgraph of $G$ is bipartite whenever $n$ is sufficiently large and $\delta(G)\ge0.791n$.
We prove that the same conclusion holds for every $n$ provided that $\delta(G)\ge3n/4$.

\begin{theorem}\label{thm:main}
Let $G$ be a graph of order $n$ with $\delta(G)\ge3n/4$.
Then every largest triangle-free subgraph of $G$ is bipartite.
In particular, $t(G)=b(G)$.
\end{theorem}

Combining Theorems~\ref{thm:sharp} and~\ref{thm:main}, we obtain $\delta_c=3/4$.
Theorem~\ref{thm:main} also yields a bound on $t(G)-b(G)$ when some vertices have degree less than $3n/4$.

\begin{corollary}\label{cor:deficit}
If $G$ has $n$ vertices and $\delta(G)<3n/4$, then
\begin{equation*}
 t(G)-b(G)<\sum_{v\in V(G)}\max\{0,3n/4-d_G(v)\}.
\end{equation*}
\end{corollary}

For a graph $G$ of order $n$ with $\delta(G)\ge3n/4$, Theorem~\ref{thm:main} is equivalent to the inequality $e(H)<b(G)$ for every nonbipartite triangle-free subgraph $H$ of $G$.
Balogh, Keevash, and Sudakov~\cite{BKS} identified two difficulties in lowering the minimum degree bound to $3n/4$.
One is to describe the graph that remains after deleting vertices of small degree from $H$.
The other is to bound $b(G)$ from below when this graph lies in a blow-up of $C_5$.

Following Balogh, Keevash, and Sudakov~\cite{BKS}, we successively delete vertices of minimum degree from $H$.
We stop as soon as the remaining graph is bipartite or its minimum degree exceeds a bound that depends on its order.
If the remaining graph is bipartite, we choose a nonempty subgraph $B$ of it with largest possible minimum degree.
Since each of the preceding graphs contains $B$ and is nonbipartite, we can use Lemma~\ref{lem:reverse} to bound the number of edges lost in the last few deletions in terms of $\delta(B)$.

If the remaining graph is nonbipartite, we extend it to a maximal triangle-free graph on the same vertex set.
The structure theorem of Brandt and Thomass\'e~\cite{BT,LPR2}, together with an estimate on the sizes of the parts, reduces the problem to blow-ups of five Andr\'asfai graphs.
For the smallest of these graphs, $C_5$, we estimate the five terms in the average used in~\cite{BKS} both separately and in pairs.
For each of the other four graphs, we compare two lower bounds on $b(G)$ obtained from a largest part and one of the two parts next to it in the cyclic order.

\setlength{\abovedisplayskip}{5.5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{5.5pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 1pt}
\setlength{\jot}{2pt}
\setlength{\intextsep}{9pt plus 2pt minus 2pt}

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation}

For $v\in V(G)$, we denote its neighbourhood by $N_G(v)$ and its degree by $d_G(v)=|N_G(v)|$.
For disjoint sets $X,Y\subseteq V(G)$, let $e_G(X,Y)$ count the edges joining $X$ and $Y$.
If $X,Y$ partition $V(G)$, these edges form a \emph{cut} of $G$.
Since every cut is bipartite and every bipartite subgraph lies in a cut, $b(G)=\max_{X\subseteq V(G)}e_G(X,V(G)\setminus X)$.

In a \emph{blow-up} of $J$, we replace each vertex by a nonempty independent set, called a part, and join two parts completely if and only if the corresponding vertices are adjacent.
If all parts have size $a$, the resulting graph $T$ has order $a|V(J)|$, minimum degree $a\delta(J)$, and $a^2e(J)$ edges.
We also have $b(T)=a^2b(J)$.
In a largest cut we may place each part in turn on the side containing fewer of its common neighbours, breaking ties arbitrarily.
This does not decrease the size of the cut, which now has at most $a^2b(J)$ edges, with equality for the blow-up of a largest cut of $J$.

We say that a triangle-free graph is \emph{maximal triangle-free} if adding any missing edge creates a triangle.
Following Balogh, Keevash, and Sudakov~\cite{BKS}, we denote by $F_k$ the Andr\'asfai graph~\cite{Andrasfai} on $\Z_{3k-1}$ for $k\ge1$.
The neighbours of $i$ in $F_k$ are $i+1,i+4,\ldots,i+3k-2$, where addition is taken modulo $3k-1$.
In particular, $F_1=K_2$ and $F_2=C_5$.

\subsection{Tools}

\begin{lemma}[Balogh, Keevash, and Sudakov~\cite{BKS}]\label{lem:extend}
If $B$ is a bipartite subgraph of $G$ and $a$ edges of $G$ have at least one end outside $V(B)$, then $b(G)\ge e(B)+a/2$.
\end{lemma}
Taking $V(B)=\varnothing$ in Lemma~\ref{lem:extend}, we obtain $b(G)\ge e(G)/2$.

\begin{lemma}\label{lem:reverse}
Let $J$ be a triangle-free graph of order $M$, and let $B$ be a nonempty bipartite subgraph of $J$ with $\delta(B)\ge r>0$.
If $M\le3r$ and $J$ is not bipartite, then $\delta(J)\le(M-r)/2$.
\end{lemma}

\begin{proof}
Suppose for a contradiction that $\delta(J)>(M-r)/2$.
Let $B_1$ and $B_2$ be the parts of $B$.
As each has at least $r$ vertices, at most $M-2r\le(M-r)/2$ vertices lie outside $V(B)$.
Hence every vertex of $J$ has a neighbour in $V(B)$.
If $v$ has neighbours $u_1\in B_1$ and $u_2\in B_2$, then $N_B(u_1)$ and $N_B(u_2)$ lie in different parts and both avoid $N_J(v)$ since $J$ is triangle-free.
This implies $d_J(v)\le M-2r$, a contradiction.

It follows that the sets $X_i=\{v\in V(J):N_J(v)\cap B_i\ne\varnothing\}$, $i=1,2$, partition $V(J)$.
If $uv$ is an edge in $X_i$, then $N_J(u)$ and $N_J(v)$ are disjoint and both avoid $B_{3-i}$.
This implies $d_J(u)+d_J(v)\le M-r$, contrary to our assumption on $\delta(J)$.
Thus $X_1$ and $X_2$ form a bipartition of $J$, a contradiction.
\end{proof}

The \emph{Vega graphs} arose from a construction of Brandt and Pisanski~\cite{BP}.
For an integer $r\ge2$, we take the disjoint union of $F_r$, the cycle $avcubwa$, and the edge $xy$.
We join $x$ to $a,b,c$ and $y$ to $u,v,w$.
For $j=0,1,2$, let $V_j$ consist of the vertices of $F_r$ whose labels in $\{0,\ldots,3r-2\}$ are congruent to $j$ modulo $3$.
We join both $a$ and $u$ to every vertex of $V_0$, both $b$ and $v$ to every vertex of $V_1$, and both $c$ and $w$ to every vertex of $V_2$.
We obtain a Vega graph by deleting any subset of $\{y,3r-2\}$, including the empty set.
Multiplication by $3$ modulo $3r-1$ maps the neighbours $r,\ldots,2r-1$ of $0$ in the labelling of \L uczak, Polcyn, and Reiher~\cite{LPR1} to $1,4,\ldots,3r-2$ in ours.

\begin{lemma}\label{lem:bt}
Every maximal triangle-free graph of order $m$ with minimum degree greater than $m/3$ is a blow-up of a graph $J$ with positive integer weights $\omega_i$ and an integer $k\ge1$ such that
\[
 \sum_{i\in V(J)}\omega_i=3k-1\quad \text{and} \quad \sum_{j\in N_J(i)}\omega_j=k\quad(i\in V(J)).
\]
Either $J=F_k$ with all weights equal to one, or $J$ is a Vega graph.
If $J$ is obtained from $F_r$ by the Vega construction with $d$ vertices deleted, then $k=9r-6-d\ge10$.
In this case, for each $i\in V(J)$, there is a list of open neighbourhoods in $J$, with repetitions allowed, covering $i$ exactly $k-\omega_i-1$ times and every other vertex $k-\omega_i$ times.
\end{lemma}

The classification is due to Brandt and Thomass\'e~\cite{BT,LPR2}.
For each of the four choices of deleted vertices, we use the weights of Brandt and Thomass\'e~\cite{BT} in the notation of \L uczak, Polcyn, and Reiher~\cite{LPR1}.
We partition the vertices of a Vega graph $J$ into the two classes $\{x,y\}$ and $\{0,3r-2\}$ and the remaining singletons, omitting any deleted vertices.
For each class $S$, the neighbourhood counts of \L uczak, Polcyn, and Reiher~\cite{LPR1} yield a list covering every vertex $\sum_{j\in S}\omega_j$ times and each vertex of $S$ once more.
Deleted vertices have multiplicity zero as centres of these neighbourhoods.

For each $i\in V(J)$, \L uczak, Polcyn, and Reiher~\cite{LPR1} find two disjoint neighbourhoods avoiding $i$ such that the removal of $i$ and both neighbourhoods leaves a union of whole classes.
Since each neighbourhood has weight $k$, these classes have total weight $3k-1-2k-\omega_i=k-1-\omega_i$.
Combining their lists and adding the two neighbourhoods, we cover $i$ exactly $k-\omega_i-1$ times and every other vertex exactly $k-\omega_i$ times.

\section{Reduction to five Andr\'asfai graphs}\label{sec:structure}

Let $T$ be a blow-up of $J$ as in Lemma~\ref{lem:bt}, with $m$ vertices.
For each part $U_i$, let $N_i$ be the common neighbourhood of its vertices.
We measure sizes in units of $m/3$ and let
\begin{equation}\label{eq:wp}
 w_i=\frac{3|U_i|}{m},\quad p_i=\frac{3|N_i|}{m}-1,\quad \text{and} \quad
 q=\sum_i w_i p_i=\frac{18e(T)}{m^2}-3.
\end{equation}
The last equality follows from $\sum_i|U_i||N_i|=2e(T)$.

\begin{lemma}\label{lem:edge}
If $k\ge2$, $p_i\ge\lambda\ge0$ for every $i$, and $a=3k-1$, then
\[
 a\lambda\le1\quad \text{and} \quad q\le3\lambda+(1-(a-3)\lambda)(1-a\lambda).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:bt}, the centres of the neighbourhoods containing each part have total weight $k$.
Thus $\sum_i\omega_i(1+p_i)=k\sum_iw_i=3k$, so $\sum_i\omega_i p_i=1$ and $a\lambda\le1$.

For $J=F_k$, the translates of $\{1,4,\ldots,3k-2\}$ by $-1,0,1$ list the integers from $0$ to $3k-1$ exactly once.
Thus the neighbourhoods of $i-1,i,i+1$ cover every vertex once and $i$ once more.
Adding their sizes and using $\sum_i p_i=1$, we obtain
\begin{equation}\label{eq:triple}
 w_i=p_{i-1}+p_i+p_{i+1}\le 1-(a-3)\lambda.
\end{equation}
Since each vertex has degree $k$ in $F_k$, the remaining $a-3$ neighbourhoods cover $i$ exactly $k-2$ times and every other vertex $k-1$ times.

Thus for either choice of $J$ the list covers $i$ exactly $k-\omega_i-1$ times and every other vertex $k-\omega_i$ times.
Each neighbourhood has weight $k$, so the list has length $((k-\omega_i)a-\omega_i)/k=a-3\omega_i$.
Summing the sizes of the corresponding neighbourhoods in $T$, we obtain $(a-3\omega_i)(1+\lambda)\le3(k-\omega_i)-w_i$.
Since $a\lambda\le1$ and $\omega_i\ge1$, it follows that $w_i\le1-a\lambda+3\omega_i\lambda\le\omega_i(1-(a-3)\lambda)$.
Multiplying by $p_i-\lambda\ge0$ and summing, we obtain the result from $\sum_i\omega_i(p_i-\lambda)=1-a\lambda$ and $\sum_iw_i(p_i-\lambda)=q-3\lambda$.
\end{proof}

For $0\le s\le1$, let $\beta=7/12$, $a(s)=\max\{s-\beta,0\}$, and
\[
 D(s)=\frac s3+\frac{a(s)}{51}\quad \text{and} \quad
 \Phi(s)=\frac3{16}-\frac{1-s^2}6-\frac{(1-\beta)^2-a(s)^2}{102}.
\]
We have $\Phi(1)=3/16$ and $\Phi'(s)=D(s)$.
For $s\le\beta$, we have $a(s)=0$, so
\begin{equation}\label{eq:small}
 \Phi(s)-\frac{2s^2}9=\eps_0+\frac{\beta^2-s^2}{18}\quad \text{and} \quad
 \eps_0=\Phi(\beta)-2\beta^2/9=5/22032 .
\end{equation}

\begin{lemma}\label{lem:reduce}
Let $H$ be a nonbipartite triangle-free graph of order $m=sN$, where $0<s\le1$.
If $\delta(H)>ND(s)$ and $e(H)>(\Phi(s)-\eps_0)N^2$, then $s>\beta$ and $H$ is a spanning subgraph of a blow-up of $F_k$ for some $2\le k\le6$.
\end{lemma}

\begin{proof}
We extend $H$ to a maximal triangle-free graph $T$ on the same vertex set.
Since $\delta(T)\ge\delta(H)>ND(s)\ge m/3$, Lemma~\ref{lem:bt} implies that $T$ is a blow-up of an Andr\'asfai graph or a Vega graph.
As $H$ is nonbipartite, we have $k\ge2$.
Taking $\lambda=0$ in Lemma~\ref{lem:edge}, we obtain $q\le1$, so $e(H)\le e(T)\le 2m^2/9$ by~\eqref{eq:wp}.
Hence $s>\beta$ by~\eqref{eq:small} and the lower bound on $e(H)$.

Now let $\lambda=3D(s)/s-1=(1-\beta/s)/17$, so that $p_i\ge\lambda$ for every $i$.
If $k\ge7$, then $a=3k-1\ge20$ and the factors $1-(a-3)\lambda$ and $1-a\lambda$ in Lemma~\ref{lem:edge} are nonnegative and decrease with $a$.
Hence, by~\eqref{eq:wp} and Lemma~\ref{lem:edge}, we have
\begin{equation*}
 \frac{e(H)}{N^2}\le\frac{s^2}{18}\bigl(3+3\lambda+(1-17\lambda)(1-20\lambda)\bigr)
 =\Phi(s)-\eps_0.
\end{equation*}
This contradicts our assumption on $e(H)$, so $k\le6$.
Since every Vega graph has $k\ge10$, we conclude that $T$ is a blow-up of $F_k$ for some $2\le k\le6$.
\end{proof}

\section{Proofs of Theorem~\ref{thm:main} and Corollary~\ref{cor:deficit}}\label{sec:mainproof}

\begin{theorem}\label{thm:key}
Let $G$ have order $N$ and minimum degree at least $3N/4$.
For some absolute constant $c>0$, every nonbipartite triangle-free subgraph $H$ of $G$ with $sN$ vertices and $\delta(H)>ND(s)$ satisfies
\begin{equation*}
 \frac{e(H)}{N^2}<\Phi(s)+\frac{b(G)}{N^2}-\frac3{16}-c(1-s).
\end{equation*}
\end{theorem}

\begin{proof}[\textnormal{\textbf{Proof of Theorem~\ref{thm:main} using Theorem~\ref{thm:key}}}]
We suppose, for a contradiction, that a graph $G$ with $\delta(G)\ge3|V(G)|/4$ contains a nonbipartite triangle-free subgraph $H$ with $e(H)\ge b(G)$.
Adding isolated vertices if necessary, we may assume $V(H)=V(G)$.
Replacing each vertex in both graphs by $a$ independent vertices multiplies $e(H)$ and $b(G)$ by $a^2$ and preserves the hypotheses.
Thus we may suppose that $N=|V(G)|$ is sufficiently large.
By Lemma~\ref{lem:extend}, $b(G)\ge e(G)/2\ge3N^2/16$.
Starting with $H_N=H$, we delete a vertex of minimum degree from $H_i$ to obtain $H_{i-1}$ whenever $H_i$ is nonbipartite and $\delta(H_i)\le ND(i/N)$.
Let
\[
 M_i=\frac{e(H_i)-b(G)+(N-i)/4}{N^2}+\frac3{16}.
\]
The term $(N-i)/4$ cancels the linear term in $\binom{N-i}{2}/2$.
As $e(H)\ge b(G)$, we have $M_N\ge\Phi(1)$.
For each deletion, taking $s=i/N$ and using $a(s-1/N)^2\le(a(s)-1/N)^2$, we obtain
\[
 M_i-M_{i-1}\le\frac{D(s)}N-\frac1{4N^2}
 <\frac{D(s)}N-\frac3{17N^2}\le\Phi(s)-\Phi(s-1/N),
\]
where $3/17=1/6+1/102$.
It follows by induction that $M_i>\Phi(i/N)$ after every deletion.
If the last graph $H_i$ is nonbipartite, then $\delta(H_i)>ND(s)$ for $s=i/N$.
Theorem~\ref{thm:key} now gives $M_i<\Phi(s)-(c-1/(4N))(1-s)\le\Phi(s)$ for sufficiently large $N$, a contradiction.

Let $H_j$ be the first bipartite graph in the sequence and let $u=j/N<1$.
At least $3N(N-j)/4-\binom{N-j}{2}$ edges of $G$ meet the deleted vertices, since only edges between them are counted twice in the degree sum.
Hence $b(G)-e(H_j)$ is at least half this number by Lemma~\ref{lem:extend}, and we obtain
\begin{equation}\label{eq:upper}
 \Phi(u)<M_j\le P(u)\quad\text{and} \quad P(s)=s^2/4-s/8+1/16.
\end{equation}
On the other hand, for $\beta\le s\le1$ we expand $a(s)^2=(s-\beta)^2$ to obtain
\begin{equation}\label{eq:difference}
 \Phi(s)-P(s)=(1-s)(90s-49)/1224\ge0 .
\end{equation}
By~\eqref{eq:upper} and~\eqref{eq:difference}, $u<\beta$.
Since $b(G)\ge3N^2/16$, we have $e(H_j)/N^2\ge M_j-1/(4N)>2u^2/9$ by~\eqref{eq:small} for $1/(4N)<\eps_0$.

We choose a nonempty subgraph $B$ of $H_j$ with largest possible minimum degree $r$.
Both parts of $B$ have at least $r$ vertices, so $2r\le j$.
By the choice of $B$, every nonempty subgraph of $H_j$ has a vertex of degree at most $r$.
Deleting such vertices until $2r$ remain leaves at most $r^2$ edges by bipartiteness.
Thus $2j^2/9<e(H_j)\le r(j-2r)+r^2=r(j-r)$, which implies $r>j/3$.

For $j<i\le3r$, the graph $H_i$ contains $B$ and is nonbipartite by the choice of $j$.
Let $x=3r/N$, so $u<x\le3u/2<1$.
By Lemma~\ref{lem:reverse}, the vertex deleted from $H_i$ has degree at most $(i-r)/2$.
Summing $N^2(M_i-M_{i-1})\le(i-r)/2-1/4=(i^2-(i-1)^2)/4-r/2$ over these indices, we obtain
\begin{equation}\label{eq:back}
 \Phi(x)<M_{3r}\le M_j+\frac{x^2-u^2}4-\frac{x(x-u)}6 .
\end{equation}
In~\eqref{eq:back} we use $M_j\le P(u)$ from~\eqref{eq:upper} and $M_j\le r(j-r)/N^2+1/(4N)$ in turn.
Taking $t=(x-u)/2$ and using $r/N=x/3$, we obtain
\begin{equation}\label{eq:bounds}
 \Phi(x)-P(x)<(1/4-x/3)t\quad \text{and} \quad
 t^2<2x^2/9-\Phi(x)+1/(4N).
\end{equation}
By~\eqref{eq:small}, the second inequality implies $x>\beta$.
The first and~\eqref{eq:difference} then give $x<3/4$.

Let $\ell(x)=(41x-23)/51$, which is positive for $x>\beta$.
Substituting the expressions for $\ell(x)$, $\Phi(x)$, and $P(x)$, we obtain
\begin{align*}
 \ell(x)^2-(2x^2/9-\Phi(x))&=(24992x^2-30652x+9399)/41616,\\
 \Phi(x)-P(x)-(1/4-x/3)\ell(x)&=(238x^2-291x+89)/1224 .
\end{align*}
The numerators have positive leading coefficients and discriminants $-54128$ and $-47$, respectively.
Thus the first difference exceeds $1/(4N)$ for sufficiently large $N$.
Since $x<3/4$, the first inequality in~\eqref{eq:bounds} gives $t>\ell(x)$ and the second gives $t<\ell(x)$, a contradiction.
\end{proof}

\begin{proof}[\textnormal{\textbf{Proof of Corollary~\ref{cor:deficit}}}]
Let $D>0$ denote the sum in the corollary.
We may suppose that $t(G)>b(G)$.
Replacing each vertex by four independent vertices, we obtain a graph with maximum cut size $16b(G)$ containing a nonbipartite triangle-free subgraph with $16t(G)$ edges.
The sum of the degree deficits from $3n$ is $16D$.
While some vertex has degree below $3n$, we add a missing edge incident with it.
Each addition decreases this sum by at least one and increases the maximum cut size by at most one.
The final graph has minimum degree at least $3n$, so Theorem~\ref{thm:main} implies $16t(G)<16b(G)+16D$.
\end{proof}

\section{Proof of Theorem~\ref{thm:key}}\label{sec:cutproof}

Let $G$ have order $N$ and minimum degree at least $3N/4$.
Let $T\subseteq G$ be a blow-up of $F_k$, $2\le k\le6$, with $m=sN$ vertices, $s\ge\beta$, and $\delta(T)\ge ND(s)$.
With the notation in~\eqref{eq:wp}, let $U=V(T)$ and
\[
 h=\frac{N-m}{m},\quad Z=\frac{18}{m^2}\left(b(G)-\frac{3N^2}{16}\right),\quad \text{and} \quad Q=\frac38+\frac35h+\frac25h^2.
\]
Then $0\le h\le5/7$ and $p_i\ge\lambda:=3D(s)/s-1=(5-7h)/204$.
As $X$ ranges over the subsets of $V(G)$, the average of $e_G(X,V(G)\setminus X)$ is $e(G)/2$~\cite{AS}, since each edge is counted for exactly half of the subsets.
Since $e(G)/2\ge3N^2/16$ and the cut with $X=\varnothing$ is empty, we have $Z>0$.

\subsection{Counting missing edges}

Let $V=V(G)$, $R=3(1+h)/4$, and $|X|_*=3|X|/m$, so $|V|_*=4R$.
For distinct $x,y$, let $C_{xy}$ be one if $xy$ is missing in $G$ and zero otherwise.
We take $C_{xx}=1+d_G(x)-3N/4\ge1$, so each row sums to $N/4$.
For $C(X,Y)=(9/m^2)\sum_{x\in X,y\in Y}C_{xy}$, we have $C(X,V)=R|X|_*$.
Since $|V\setminus U|_*=3h$, it follows that
\begin{equation}\label{eq:inside}
 C(U,U)\ge C(V,V)-2C(V\setminus U,V)=4R^2-6hR=\tfrac94(1-h^2).
\end{equation}

For $-1\le z_x\le1$, we place each vertex $x$ independently on the two sides of a cut with probabilities $(1+z_x)/2$ and $(1-z_x)/2$.
Then each edge $xy$ crosses the cut with probability $(1-z_xz_y)/2$.
Counting both orders and noting that $(1-C_{xx})(1-z_x^2)\le0$, we obtain $4b(G)\ge\sum_{x,y}(1-C_{xy})(1-z_xz_y)$.
Together with $\sum_{x,y}(1-C_{xy})=3N^2/4$, this yields
\begin{equation}\label{eq:mean}
 2Z\ge\frac9{m^2}\sum_{x,y} C_{xy}z_xz_y-\sigma^2,\quad
 \sigma=\frac3m\sum_xz_x .
\end{equation}
In particular, taking $z_x=v_i$ on each $U_i$ and zero outside $U$, we have $\sigma=\sum_i w_i v_i$.

\subsection{The 5-cycle}

\begin{claim}\label{claim:pentagon}
If $k=2$, then $Z>q-Q$.
\end{claim}

\begin{proof}
We use the five cyclic shifts of $(0,1,-1,1,-1)$ on the parts and take zero outside $U$.
For $i\in\Z_5$, let $u_i=C(U_{i-1},U_{i+1})$, $\alpha_i=C(U_i,U_i)/2>0$, and $d_i=C(U_i,U)=u_{i-1}+u_{i+1}+2\alpha_i$.
For the shift with zero on $U_i$, the products on the pairs counted by $u_i,u_{i\pm1},u_{i\pm2}$ are $-1,0,1$, respectively.
Moreover, this vector is the difference of the indicator functions of $N_{i+2}$ and $N_{i-2}$, so $\sigma^2=f_i:=(p_{i+2}-p_{i-2})^2$.
It follows from~\eqref{eq:mean} that
\begin{equation}\label{eq:pentcut}
 2Z\ge C(U,U)-4u_i-2d_i+2\alpha_i-f_i .
\end{equation}

Suppose for a contradiction that $Z\le q-Q$ and let $T_0=\tfrac94(1-h^2)+2Q-2q$.
We use~\eqref{eq:pentcut} at $i$, sum it over $i-1,i+1$, and average it over all five indices.
Together with~\eqref{eq:inside}, this yields
\begin{align*}
 0&>T_0-f_i-4w_{i-1}w_{i+1}-2Rw_i,\\
 0&>2T_0-f_{i-1}-f_{i+1}-2R(2w_i+w_{i-1}+w_{i+1}),\\
 0&>T_0-\tfrac15\sum_j f_j-\tfrac95(1-h^2).
\end{align*}
For the first two inequalities we use $u_i\le w_{i-1}w_{i+1}$, $u_{i-1}+u_{i+1}\le d_i$, and $d_j\le Rw_j$, omitting the positive terms $2\alpha_j$.
For the third, $\sum d_j=C(U,U)=2\sum(u_j+\alpha_j)$, so the average of the right side of~\eqref{eq:pentcut} exceeds $(C(U,U)-\sum f_j)/5$.

In the second inequality, $w_{i-1}+w_{i+1}=1+p_i$.
We choose $i$ to minimise $w_i+p_i$ and let $r=4/5-w_i-p_i$ be the difference between the mean and the minimum.
Let $t=w_i$, $v=1-t-2p_i$, $\xi=p_{i+2}-p_{i-2}$, and $\eta=p_{i-1}-p_{i+1}$.
By~\eqref{eq:triple}, the increases in $w_i+p_i$ from $i$ to its two neighbours are half of $v\pm(\xi-2\eta)$.
Both are nonnegative by our choice of $i$, so $|\xi-2\eta|\le v$.
Thus, for $j=4,5$, we have
\[
 D_j:=(\xi-3\eta)^2-j\eta^2\le\frac{j}{j-1}(\xi-2\eta)^2\le\frac{j}{j-1}v^2 .
\]
The first inequality follows since the middle term minus the first is $(\xi-2\eta+(j-1)\eta)^2/(j-1)$.
By~\eqref{eq:triple} and the definitions of $r$ and $v$, we have $q=1-2\sum_jp_jp_{j+2}$, $t=3/5-2r+v$, and
\[
 2p_{i\pm2}=1-t\pm\xi,\quad 2p_{i\mp1}=t-p_i\pm\eta,\quad \text{and} \quad p_i=4/5-r-t.
\]
In particular, $T_0=1+4\sum_jp_jp_{j+2}+h(24-29h)/20$.
Substituting these expressions into the three right sides, we obtain $L$, $B+2v^2/3-D_4/2$, and $A+3v^2/8-3D_5/10$, respectively.
By the bounds on $D_4,D_5$, it follows that $L,B,A<0$, where
\begin{align*}
 L&=t(3t+4r-27/10-3h/2)+h(24-29h)/20,\\
 B&=\tfrac32(3r-v)(1+h)-\tfrac52r^2-5rv+\tfrac{17}6v^2-\tfrac65h-\tfrac{29}{10}h^2,\\
 A&=\tfrac98(v-4r/3)^2-2r^2+\tfrac65h+\tfrac7{20}h^2 .
\end{align*}
As $A<0$ and $h\le5/7$, $0\le v<8r/3$ and $2r^2>6h/5+7h^2/20\ge2h^2$.
Hence $h<r$ and $h<5r^2/3$.

If $r\le1/3$, then $h<5r^2/3\le5r/9$.
Hence the terms involving $h$ in $B+4A/3$ sum to at least $h(2/5+r/2-73h/30)\ge0$.
As $3r\le1$ and $v<3r$, we have $3(3r-v)/2\ge9r(3r-v)/2$.
Completing the square, we find that the other terms sum to at least $11r^2-27rv/2+13v^2/3>0$, contrary to $B+4A/3<0$.
Thus $r>1/3$.

If $h\ge1/4$, then $2r^2>6h/5+7h^2/20\ge103/320$, and hence $r>2/5$.
Using $r\ge\max\{2/5,h\}$ in $L$ and completing the square in $t$, we obtain
\[
 L\ge h(24-29h)/20-\bigl(27/10+3h/2-4\max\{2/5,h\}\bigr)^2/12.
\]
The bound is concave on either side of $2/5$ and exceeds $1/200$ at $1/4,2/5,5/7$, contrary to $L<0$.

It follows that $h<1/4$.
If $r\ge3/5$, then $t\ge p_i$ by~\eqref{eq:triple}, so $2t\ge t+p_i=4/5-r$ implies $3t+4r-27/10\ge5r/2-3/2\ge0$.
Also $t\le4/5-r\le1/5$, so $h((24-29h)/20-3t/2)\ge0$.
Together these inequalities contradict $L<0$.

Thus $(r,h)$ lies in the rectangle $1/3\le r\le3/5$, $0\le h\le1/4$.
We fix $t$ and substitute $v=t+2r-3/5$ into $L+B$.
The coefficients of $r^2,h^2,t^2$ are $-7/6,-87/20,35/6$, respectively.
By concavity first in $r$ and then in $h$, the minimum occurs at a corner of the rectangle.
At $(r,h)=(1/3,0),(3/5,0),(1/3,1/4),(3/5,1/4)$ the discriminants in $t$ are $-1489/225,-21/25,-11843/7200,-1867/800$, respectively.
Thus $L+B>0$ at all four corners and hence throughout the rectangle, a contradiction.
\end{proof}

\subsection{The other four Andr\'asfai graphs}

\begin{claim}\label{claim:last}
If $3\le k\le6$, then $Z>q-Q$.
\end{claim}

\begin{proof}
We suppose, for a contradiction, that $Z\le q-Q$.
Let $U_0$ be a largest part and $w=w_0$.
As $\sum p_i=1$, $q$ is a weighted average of the $w_i$, so $Z>0$ implies $w\ge q>Q\ge3/8$.
Let $a=3k-1$, $y_i=p_i-\lambda$, $d=1-a\lambda$, and $x=w-3\lambda$.
By~\eqref{eq:triple}, $x=y_{-1}+y_0+y_1$ and $\sum y_i=d$.
We may reverse the cyclic order so that $w_1\ge w_{-1}$, whence
\[
 0\le g=w-w_1=y_{-1}-y_2\le f=w-w_{-1}=y_1-y_{-2}.
\]
Let $b=y_0$, $c=y_1$, $z=2x-d$, $J=x^2+(d-x)^2$, and $E=J+6\lambda-3a\lambda^2$.
Since $y_{-2}+y_2\le d-x$, we have
\begin{equation}\label{eq:local}
 f+g=x-b-y_{-2}-y_2\ge z-b\quad \text{and} \quad z\le b+c+g=x-y_2\le x.
\end{equation}
Let $S_j=\sum_i y_i y_{i+j}$ and $q_y=S_0+2S_1$.
In $J$ we square the sums over $\{-1,0,1\}$ and its complement separately.
Compared with $q_y$, we count the extra products $2y_{-1}y_1,2y_{-2}y_2$ and miss only the two consecutive pairs across the boundary.
As all $y_i$ are nonnegative, $q_y\le J-2y_{-1}y_1-2y_{-2}y_2+2y_{-1}y_{-2}+2y_1y_2=J-2fg$.
Expanding $q$ by~\eqref{eq:triple}, we obtain
\begin{equation}\label{eq:localq}
 q=q_y+6\lambda-3a\lambda^2\le E-2fg .
\end{equation}

\medskip\noindent\emph{Cuts separating a part from its neighbourhood.}
Let $C_i=V\setminus(U_i\cup N_i)$.
In~\eqref{eq:mean} we take $z_x=(1+9v_x)/10$, where $v_x=1,-1,0$ on $U_i,N_i,C_i$, respectively.
Since $U_i$ and $N_i$ are completely joined, the sum of $C_{xy}v_xv_y$ in units of $m^2/9$ is
\[
 C(V\setminus C_i,V\setminus C_i)=2R(w_i+1+p_i)-4R^2+C(C_i,C_i).
\]
Let $l=w_i-1-p_i$.
Then $\sigma=(4R+9l)/10$ and $(9/m^2)\sum_{x,y}C_{xy}v_x=Rl$.
Substituting into~\eqref{eq:mean} and completing the square, we obtain, with $\kappa=81/200$,
\begin{equation}\label{eq:single}
 Z\ge S(w_i,p_i)+\kappa C(C_i,C_i),\quad
 S(w,p)=\kappa\bigl(4Rw-\tfrac43(1+h)^2-(w+h-p)^2\bigr).
\end{equation}
Let $A=E-Q-S(w,\lambda)$, $L=4\kappa R$, and $B(t)=\kappa t(2(w+h-\lambda)-t)$.
For $i=0,1$, the differences between $S(w_i,p_i)$ and $S(w,\lambda)$ are $B(b)$ and $B(c+g)-Lg$, respectively.
By~\eqref{eq:local}, $z-b\le c+g\le x\le w+h-\lambda$, so $B$ is increasing up to $x$.
Since $Z\le q-Q$,~\eqref{eq:localq} and~\eqref{eq:single} imply
\begin{equation}\label{eq:two}
 2fg+B(b)\le A\quad \text{and} \quad 2fg+B(z-b)-Lg\le A.
\end{equation}

Let $K=B(z/2)-A$.
When $z,K>0$, the first inequality implies $b<z/2$.
For $0\le\theta\le1$, let $u=\theta(z/2-b)\le(z-b)/2$ and $P=2u(z-b-u)$.
By~\eqref{eq:local} and $f\ge g$, we have $2fg\ge 2g\max\{g,z-b-g\}$.
This bound increases with $g$, as it equals $2g(z-b-g)$ up to $(z-b)/2$ and $2g^2$ thereafter.
For $g\le u$, consider the concave function $2g(z-b-g)+B(z-b)-Lg$ of $g$.
Its value at zero exceeds $A$ since $B(z-b)\ge B(z/2)>A$, whereas its value at $g$ is at most $A$ by~\eqref{eq:two}.
By concavity its value at $u$ is also at most $A$.
Hence for $z,K>0$ we have
\begin{equation}\label{eq:switch}
 g\ge u\ \Longrightarrow\ 2fg\ge P
 \quad \text{and} \quad
 g\le u\ \Longrightarrow\ P+B(z-b)-Lu\le A .
\end{equation}

\medskip\noindent\emph{A lower bound for the largest part.}
For $k=5,6$, the constant, linear, and quadratic coefficients of $E-Q$ in $h$ are all negative at both $w=3/8$ and $w=8/15+h/2$.
By convexity in $w$, we have $E<Q$ throughout this interval.
Since $w>3/8$ and $E\ge q>Q$, it follows that $w>8/15+h/2$.

For $k=3,4$, we average~\eqref{eq:mean} over a list of vectors $v$ on the parts, extended by zero outside $U$.
We choose the vectors so that $\av(v_i v_j)\ge\gamma\ge0$ whenever $i=j$ or $i,j$ are nonadjacent, where $\av$ denotes the average over the list.
Since $C_{xy}=0$ between adjacent parts, we obtain from~\eqref{eq:inside}
\begin{equation}\label{eq:cyclic}
 2Z+\av(\sigma^2)\ge\gamma C(U,U)\ge\tfrac{9\gamma}4(1-h^2).
\end{equation}
For $k=4$, suppose that $w\le7/12+h/2$.
We take all eleven cyclic shifts of each of the two vectors
\begin{equation*}
 (1,-1,0,1,-1,0,1,-1,1,0,-1)\quad \text{and} \quad
 (1,-1,0,1,-1,1,-1,1,-1,1,-1).
\end{equation*}
We count each shift of the first vector twice and each shift of the second once.
For $j=0,2,3,5$, the sums $33\av(v_iv_{i+j})$ are $26,5,7,5$, respectively.
Only these distances can contribute to $C(U,U)$, so we take $\gamma=5/33$ in~\eqref{eq:cyclic}.
Since both vectors have sum zero,~\eqref{eq:triple} gives $\sigma=\sum_i(v_{i-1}+v_i+v_{i+1})y_i$.
The sums of three consecutive entries are $(-1,0,0,0,0,0,0,1,0,0,0)$ and $(-1,0,0,0,1,-1,1,-1,1,-1,1)$.
Expanding the squares and grouping products by cyclic distance, we obtain
\begin{equation*}
 \tfrac12\av\bigl(\sigma^2\bigr)
 =\frac{6S_0-7S_1+6S_2-5S_3+S_4-S_5}{33}
 \le\frac{q_y+d^2}{11}.
\end{equation*}
The inequality follows by expanding $d^2=S_0+2\sum_{j=1}^5S_j$ and comparing coefficients.
Combining this with~\eqref{eq:cyclic}, $Z\le q-Q$, $q=3(1-d^2)/11+q_y$, and $q_y\le J$, we obtain
\begin{equation*}
 0\le J+\frac{3-2d^2-11Q-15(1-h^2)/8}{12}.
\end{equation*}
The right side is convex in $w$.
At $w=3/8$ the quadratic in $h$ has three negative coefficients.
At $w=7/12+h/2$ it is convex in $h$ and less than $-1/40$ at $h=0,5/7$.
Thus it is negative throughout, a contradiction.

For $k=3$, suppose that $w\le3/4$.
We take the alternating vector $v_j=(-1)^j$ and the four shifts by $0,1,2,3$ of $(-1,1,0,-1,1,-1,0,1)$.
A further shift by four only changes the sign of the latter vector.
The averages at distances $0,2,3$ are $4/5,1/5,1/5$, so we may take $\gamma=1/5$ in~\eqref{eq:cyclic}.
For the alternating vector,~\eqref{eq:triple} gives $\sigma=-\sum_j(-1)^jp_j$.
The other four vectors are differences of rows $i$ and $i+4$ of the adjacency matrix of $F_3$, so $\sigma=p_i-p_{i+4}$.
As $p_j-y_j=\lambda$ for every $j$, we may replace $p$ by $y$ in all five expressions for $\sigma$.
Squaring and averaging, we obtain $\av(\sigma^2)/2=(S_0-S_1+S_2-S_3)/5$.

Now $d^2=S_0+2(S_1+S_2+S_3)+S_4$, so
\begin{equation*}
 q_y+(S_0-S_1+S_2-S_3)/5
 =\frac{d^2+11q_y-6S_1-4S_3-S_4}{10}.
\end{equation*}
Since $S_1\ge b(x-b)$, $q=3(1-d^2)/8+q_y$, and $q_y\le J-2fg$, we deduce from~\eqref{eq:cyclic} that
\begin{equation}\label{eq:eight}
 2fg+H(b)\le\mathcal U,\quad H(t)=\frac{6t(x-t)}{11},\quad \text{and} \quad
 \mathcal U=J-\frac{d^2}4-\frac{9+24h+7h^2}{44}.
\end{equation}
In particular, $\mathcal U\ge0$.
For fixed $w$, $\mathcal U$ decreases with $h$ since the coefficients of $h$ and $h^2$ are negative.
On each of the lines $h=0$ and $h=2w-11/9$ it is convex in $w$.
At $(h,w)=(0,3/8),(0,11/18),(5/18,3/4)$ its value is less than $-1/200$.
Thus $w>11/18$ by the first two points and $h<2w-11/9$ by the last two.
If $w\le 2/3+h/2$, then $(h,w)$ lies in the quadrilateral
\[
 11/18+h/2\le w\le\min\{3/4,2/3+h/2\},\quad h\ge0 .
\]
Throughout this quadrilateral we have $z=2w-1+2\lambda>0$ and
\begin{equation}\label{eq:four}
 K>0,\quad H(z/2)>\mathcal U,\quad 7z^2/32>\mathcal U,\quad \text{and} \quad 7z^2/32+B(z)-Lz/8>A .
\end{equation}
After substituting $\lambda=(5-7h)/204$ in~\eqref{eq:four}, we subtract the right side from the left in each inequality.
The first and last differences are concave in $h$, while the middle two have positive linear and quadratic coefficients in $h$.
Thus, for fixed $w$, each minimum occurs at an endpoint in $h$.
On $h=0$ the coefficients of $w^2$ are $-2,-2,-9/8,-153/100$, and on $h=2w-4/3$ and $h=2w-11/9$ they are all less than $-1/4$.
By concavity in $w$ on these segments, it suffices to check $(0,11/18),(0,2/3),(1/6,3/4),(5/18,3/4)$, where all four differences exceed $1/600$.

Taking $\theta=1/4$ in~\eqref{eq:switch}, we deduce from~\eqref{eq:eight} that either $P+H(b)-\mathcal U$ or $P+B(z-b)-Lu-A$ is nonpositive.
Both are concave in $b$, with leading coefficients $3/8-6/11$ and $3/8-\kappa$.
The values of $P$ at $0$ and $z/2$ are $7z^2/32$ and $0$, respectively.
Thus both expressions are positive at both ends by~\eqref{eq:four}, a contradiction.

\medskip\noindent\emph{Comparison of the two cuts.}
Since $x\le d$, we have $w_*(h)<w\le W(h):=1-(a-3)\lambda$, where the lower bounds $w_*(h)$ for $k=3$, $k=4$, and $k\ge5$ are, respectively,
\[
 \min\{3/4,2/3+h/2\},\quad 7/12+h/2,\quad \text{and} \quad 8/15+h/2 .
\]
In particular, $z=2w-1+(a-6)\lambda>0$.
Let $\delta=1+\lambda+z/2-w=(1+(a-4)\lambda)/2$, $\eta=\delta/R-1/3$, and $J_0=z^2/2-A$.
Since $3/4\le R\le9/7$ and $0\le\lambda\le5/204$, we have $1/18\le\eta<2/3$.

Suppose that
\begin{equation}\label{eq:one}
 K>z^2/160\quad \text{and} \quad J_0>z^2/160+(\eta+z/2)^4/8 .
\end{equation}
Since $K>0$, we have $0\le b<z/2$.
Taking $\theta=1-\eta$, we have $B(z-b)-B(b)=\kappa(z-2b)(2(w+h-\lambda)-z)=Lu$.
Thus the bounds agree at $g=u$, so in either case we deduce from~\eqref{eq:two} and~\eqref{eq:switch} that $P+B(b)-A\le0$.
At $b=0$ this quadratic equals $J_0-\eta^2z^2/2>z^2/160$, since $(\eta+z/2)^2\ge2\eta z$.
At $b=z/2$ it equals $K>z^2/160$.
As the coefficient of $b^2$ is $2\theta(1-\theta)-\kappa\le19/200$, the chord joining the endpoints lies at most $(19/200)b(z/2-b)\le19z^2/3200<z^2/160$ above the quadratic.
This contradicts $P+B(b)-A\le0$, so the two inequalities in~\eqref{eq:one} cannot both hold.

Let $D_0=N_0\setminus U_1$ and $D_1=N_1\setminus U_0$.
These sets are disjoint since $U_0$ and $U_1$ are completely joined and $T$ is triangle-free.
Every ordered pair outside $U_0\cup U_1$ lies in $C_0^2$ or $C_1^2$ unless it has one end in each of $D_0$ and $D_1$.
Pairs meeting $U_0\cup U_1$ contribute at most $2R(2w-g)$ and each pair between $D_0$ and $D_1$ at most one, so
\[
 C(C_0,C_0)+C(C_1,C_1)\ge4R^2-2R(2w-g)-2|D_0|_*|D_1|_* .
\]
Let $Y=b+c+g-z$ and $D=(|D_0|_*+|D_1|_*)/2$.
By~\eqref{eq:local}, we have $0\le Y\le d-x$ and $D=1+(p_0+p_1+g)/2-w=\delta+Y/2$.
For $i=0,1$ we have $|D_i|_*=D\pm(b-c+g)/2$ and $1+p_i-w_i=D\pm(b-c-g)/2$, with the upper signs for $i=0$.
Averaging~\eqref{eq:single} over $i=0,1$, we find that the two squares contribute $\kappa((b-c+g)^2-(b-c-g)^2)/4=\kappa g(b-c)$.
It follows that
\[
 Z\ge S(w,D+w-1)+\kappa\bigl(2R(R-w)-D^2+g(b-c-R)\bigr).
\]
Since $S(w,\lambda+z/2)=K+E-Q$, we obtain from $D=\delta+Y/2$ and~\eqref{eq:localq} that
\begin{align*}
 0\ge Z+Q-q\ge{}&K+\kappa\bigl(2R(R-w)-\delta^2+Y(1+h-2\delta-Y/2)\bigr)+2fg+\kappa g(b-c-R).
\end{align*}
By~\eqref{eq:local}, $b-c=2b+g-z-Y\ge z-2f-g-Y$.
As $f\ge g$, the last line is at least $(2-3\kappa)g^2-\kappa(R+Y-z)g$.
Completing the square in $g$ and using $\kappa^2/(4(2-3\kappa))<1/16$ yields
\[
 0\ge\mathcal B(Y):=K+\kappa\bigl(2R(R-w)-\delta^2+Y(1+h-2\delta-Y/2)\bigr)
 -\frac{(R+Y-z)^2}{16} .
\]
As $\mathcal B$ is concave on $[0,d-x]$, we have $\mathcal B(Y)\ge\min\{\mathcal B(0),\mathcal B(d-x)\}$.
Thus we cannot have
\begin{equation}\label{eq:both}
 \mathcal B(0)>0\quad \text{and} \quad \mathcal B(d-x)>0 .
\end{equation}

In each inequality in~\eqref{eq:one} and~\eqref{eq:both}, the left side minus the right side is concave in $(h,w)$.
Since $z^2/2-J=-d^2/2$, we have
\[
 J_0=Q+S(w,\lambda)-d^2/2-6\lambda+3a\lambda^2,\quad
 \text{and} \quad K=J_0+B(z/2)-z^2/2 .
\]
Since $rw^2+swh+th^2=r(w+sh/(2r))^2+(4rt-s^2)h^2/(4r)$, it suffices for concavity of a quadratic that $r<0$ and $4rt-s^2>0$.
The linear parts of $\lambda,R,z,\delta$ are $-7h/204,3h/4,2w-7(a-6)h/204,-7(a-4)h/408$, respectively.
For $J_0,K,\mathcal B(0),\mathcal B(d-x)$ we obtain $r=-81/200,-2,-9/4,-553/200$, respectively, and $4rt-s^2>3/4$ in each case for $a=8,11,14,17$.
Moreover, $\eta$ is a positive multiple of $1/(1+h)$ plus a constant.
Thus $\eta+z/2$ is positive and convex, so its fourth power is convex, as is $z^2$.

Let $X_t=(t,w_*(t))$ and $Y_t=(t,W(t))$.
Taking $h_0=1/6$ and $h_1=11/27$, we divide the region $0\le h\le5/7$, $w_*(h)\le w\le W(h)$ into two quadrilaterals by the segment $X_{h_0}Y_{h_1}$.
For $a=8$ the lower boundary changes slope at $X_{h_0}$.
At each indicated vertex the entry is $10^4$ times the smaller of the two corresponding differences, rounded down.
\[
\begin{array}{c|rrrr|rrrr}
 a&\multicolumn{4}{c|}{\eqref{eq:one}}&\multicolumn{4}{c}{\eqref{eq:both}}\\
 &X_0&Y_0&X_{h_0}&Y_{h_1}&X_{h_0}&Y_{h_1}&X_{5/7}&Y_{5/7}\\ \hline
 8&61&357&92&10&14&2&1787&976\\
 11&73&782&8&108&318&349&1424&976\\
 14&206&1087&77&189&538&670&1677&976\\
 17&584&1209&450&251&823&967&1677&976
\end{array}
\]
At $Y_{11/27}$ for $a=8$ we have $\lambda=29/2754$, $w=2609/2754$, and $x=d=z=1261/1377$.
Thus both values in~\eqref{eq:both} equal $123647/606761280$, between $2/10^4$ and $3/10^4$.
Every point of a quadrilateral is a convex combination of its vertices.
Since the entries are positive, concavity implies that~\eqref{eq:one} holds throughout the first quadrilateral and~\eqref{eq:both} throughout the second.
This contradicts the fact that neither pair of inequalities can hold.
\end{proof}

\begin{proof}[\textnormal{\textbf{Proof of Theorem~\ref{thm:key}}}]
We fix $0<c<\min\{\eps_0,\beta/(18\cdot340)\}$.
If $e(H)/N^2\le\Phi(s)-\eps_0$, the result follows from $b(G)\ge3N^2/16$ and $c<\eps_0$.
Otherwise, by Lemma~\ref{lem:reduce}, $s>\beta$ and $H$ is a spanning subgraph of a blow-up $T$ of $F_k$ for some $2\le k\le6$.
Let $G^+=G\cup T$ and $d=|E(T)\setminus E(G)|$.
Each cut gains at most $d$ edges, while $e(T)\ge e(H)+d$ since $H$ contains no new edge.
Hence $e(H)-b(G)\le e(T)-b(G^+)$.
Since $\delta(G^+)\ge3N/4$ and $\delta(T)\ge\delta(H)>ND(s)$, Claims~\ref{claim:pentagon} and~\ref{claim:last} imply $Z>q-Q$ for $G^+$ and $T$.
For $s=1/(1+h)$ we have
\begin{equation*}
 \frac{18\Phi(s)}{s^2}-3-Q=\frac{h(2+3h)}{680}\ge\frac h{340}.
\end{equation*}
Combining these bounds and using $s>\beta$, we obtain
\begin{align*}
 \frac{e(H)-b(G)}{N^2}
 &\le\frac{e(T)-b(G^+)}{N^2}=\frac{s^2}{18}(3+q-Z)-\frac3{16}\\
 &<\Phi(s)-\frac3{16}-\frac{s(1-s)}{18\cdot340}
 \le\Phi(s)-\frac3{16}-c(1-s).\qedhere
\end{align*}
\end{proof}

\phantomsection

\end{document}